\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage[letterpaper,hmargin=1.05in,vmargin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Positive-temperature spin-glass order on the three-branch Migdal--Kadanoff lattice with odd-integer couplings},pdfauthor={Yan Ru Pei}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\Prb}{\mathbb P}
\newcommand{\E}{\mathbb E}
\newcommand{\Z}{\mathbb Z}
\newcommand{\OD}{2\Z+1}
\newcommand{\law}{\mathcal L}
\newcommand{\Tz}{T_0}
\newcommand{\eqd}{\mathrel{\overset{d}{=}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newif\ifappendixincluded
\appendixincludedtrue
\title{Positive-temperature spin-glass order on the three-branch\\ Migdal--Kadanoff lattice with odd-integer couplings}
\author{Yan Ru Pei}
\date{Version 3, December 9, 2026}
\begin{document}
\maketitle
\begin{center}\small \href{https://doi.org/10.5281/zenodo.25026694}{10.5281/zenodo.25026694}\end{center}
\begin{abstract}
We prove positive-temperature spin-glass order for independent fair $\pm1$ couplings on the hierarchical diamond with three branches of length two whenever $\beta\ge(3063/50)\log2\approx42.46$. Together with the result for four or more branches, this gives the common sufficient inverse temperature $\beta\ge45$ for every branch number $n\ge3$ at scale factor two. For three branches and any symmetric iid odd-integer coupling law, including unbounded laws, we obtain order for $\beta\ge(371/4)\log2\approx64.29$. For three branches, the maximum probability in a unit interval decays geometrically from generation 842 for fair signs and 970 for the general class. This gives disorder-averaged pole order, fixed-pole Edwards--Anderson order and a strictly positive limit inferior for the free-pole squared site overlap. The bounds follow by enclosing the effective couplings at the first few generations and propagating the ranks of separated chains.
\end{abstract}

\section{Introduction and main theorem}
Starting from a single edge with endpoints $A,B$, construct the generation-$N$ diamond $D_N$ by replacing each edge at each step by three parallel paths of two edges. Equivalently, $D_N$ has six independent copies of $D_{N-1}$ arranged in three series pairs. Give its edges independent, identically distributed couplings $J_{xy}$ with a symmetric probability law $\mu$ on the odd integers $\OD$. The binary case assigns mass $1/2$ to each of $\pm1$. At inverse temperature $\beta>0$ the Ising Gibbs weight of a spin configuration is proportional to $\exp(\beta\sum_{xy}J_{xy}\sigma_x\sigma_y)$. The dimensionless effective coupling of a subdiamond is $\xi=\tfrac12\log(Z_{++}/Z_{+-})$, where $Z_{ab}$ sums its interior spins with fixed terminal spins $a,b$. Its law depends only on its generation and obeys the exact recursion \cite{gk,pei-binary}
\begin{equation}\label{eq:rec}
 \xi_0=\beta J,\qquad \xi_{k+1}\eqd\sum_{i=1}^3\xi_k^{i,1}\star\xi_k^{i,2},
 \qquad a\star b=\tfrac12\log\frac{\cosh(a+b)}{\cosh(a-b)}
\end{equation}
with six independent inputs on the right. Define $Q_h(X)=\sup_x\Prb(x<X\le x+h)$ for $h>0$.

\begin{theorem}\label{thm:positive}
For either row of the table below, every finite $\beta\ge\beta_0$ and every integer $i\ge0$ satisfy
\begin{equation}\label{eq:main-bound}
 Q_1(\xi_{K+i})\le\frac{3/2+f_c/2}{L_0}\,\gamma^{-i},
 \qquad \gamma=\lambda\,2^{-1/100}>1 .
\end{equation}
Here $\lambda=509/500$, $L_0=700/3$, and $f_c=15307083823375/17592186044416$. 
\[
\begin{array}{lcc}
\text{Common edge law}&\beta_0&K\\ \hline
\text{Any symmetric probability on }\OD&(371/4)\log2&970\\
\text{Fair signs }\pm1&(3063/50)\log2&842
\end{array}
\]
The bound in the first row is uniform over the indicated probability laws.
\end{theorem}

Write $\langle\cdot\rangle$ for the free-pole Gibbs expectation, $\langle\cdot\rangle_{a,b}$ for the Gibbs expectation with fixed pole spins, and $\E$ for the disorder average. A vertex has level $j$ if it is the central site in a branch of a generation-$j$ subdiamond. Two independent replicas $\sigma,\tau$ with the same disorder have site overlap $R_{12}=|V(D_N)|^{-1}\sum_x\sigma_x\tau_x$.

\begin{theorem}\label{thm:physical}
Under either set of assumptions in Theorem~\ref{thm:positive}, $\E\langle\sigma_A\sigma_B\rangle^2\to1$ as $N\to\infty$. For a vertex $x$ of level $j$, $\E\langle\sigma_x\rangle_{a,b}^2\to1$ as $j\to\infty$, uniformly over $N\ge j$ and pole spins $a,b$. With free poles, $\liminf_{N\to\infty}\E\langle R_{12}^2\rangle>0$.
\end{theorem}

\begin{corollary}\label{cor:allbranches}
For independent fair $\pm1$ couplings on the diamond of scale factor two and any integer number $n\ge3$ of branches, the three conclusions of Theorem~\ref{thm:physical} hold at every finite $\beta\ge45$.
\end{corollary}
\begin{proof}
For $n=3$, $(3063/50)\log2<45$ and Theorem~\ref{thm:physical} applies. For every $n\ge4$ use the fair-binary order theorem of \cite{pei-binary}, with sufficient inverse temperature $45$.
\end{proof}

\paragraph{Related work.}
For binary couplings, Okuyama and Ohzeki \cite{oo-binary} proved absence of order for two branches. For the fair binary law, Pei \cite{pei-binary} obtained positive-temperature order at four or more branches and left the three-branch case open. For Gaussian couplings, \cite[Theorem~B]{pei-density} gave order at three branches using a certified continuous comparison distribution. Okuyama and Ohzeki \cite[Sec.~III.2, Lemma~7]{oo} use Birnbaum's peakedness order \cite{birnbaum} for symmetric unimodal densities and discuss extending their results to discrete couplings. At zero temperature, Miller \cite[Theorems A and C]{miller} reported geometric escape and decay of the peak atom for the fair binary law at every branch number at least three. His November 2026 report describes computational checks and states that specialist review was pending. Our positive-temperature proof uses a finite zero-temperature starting calculation. The subsequent steps work directly with dimensionless couplings.

Version~1 \cite{v1} established order for all symmetric odd-integer edge laws at $\beta\ge100+16\cdot6^{83}$. Version~2 \cite{v2} lowered the sufficient thresholds to $137(\log2)/2$ for fair signs and $187(\log2)/2$ for the general class. Here signed bounds on the early physical couplings give larger guaranteed chain spacings. They improve the initial temperatures while retaining the certified generation counts and the geometric rate of version~2. The critical temperature remains undetermined.

At three branches a uniform input can raise the peak density by a factor $11/10$ in one zero-temperature step \cite[remark on sharpness for $n=3$]{pei-density}. \ifappendixincluded Appendix~\ref{sec:counterexample} shows that even a two-step finite-temperature contraction over arbitrary symmetric atomic inputs fails for fixed window widths.\fi\ Our iteration instead controls the distribution of lengths of separated chains. The lengths have a continuous comparison law even when the physical couplings have atoms.

\section{Separated chains for the physical coupling}
An $h$-chain is a finite increasing list of distinct real numbers with successive gaps at least $h>0$. Suppose a law is represented by choosing a random chain and taking a uniform site of that chain. Conditional on chain size $r$, define a separate comparison variable $P$ uniform on $[-r/2,r/2]$. Its law is a mixture of centered uniforms, with
\begin{equation}\label{eq:B}
 B(s):=\Prb(|P|\le s/2)=\E\frac{\min(s,r)}r,\qquad s\ge0.
\end{equation}
A half-open interval of length $h$ contains at most one chain site, so the physical variable $X$ has $Q_h(X)\le B(1)$. The positions of different chains can overlap.

\begin{lemma}[Series pair]\label{lem:series}
Given two independent copies of such a represented input and $h>\log2$, their $\star$-series output has a representation by $(h-\log2)$-chains. Its comparison variable $P_b$ satisfies
\[
 \Prb(|P_b|\le s/2)\le 2B(s)-B(s)^2\qquad(s\ge0).
\]
\end{lemma}

\begin{proof}
Order magnitudes using independent uniform $[0,1]$ marks to break ties. Draw a candidate larger input $y$ with its mark $t$. Independently draw an input chain $C$ with its original weight and give its $r$ sites independent marks. Retain those sites $z$ for which the marked pair $(|z|,\mathrm{mark})$ is lexicographically less than $(|y|,t)$, and let $R$ be their number. Weight this retained list by $2R/r$ relative to the sampling measure and choose a uniform retained site; empty lists have weight zero. This recovers the two-input law with its larger member designated, since each retained site contributes $2/r$ times its original chain weight and the two possible orientations have equal laws. In particular the mixture is normalized.

For $|z|\le |y|$, the $\log\cosh$ formula in \eqref{eq:rec} gives $|z\star y-\operatorname{sgn}(y)z|\le(\log2)/2$ (use sign $+1$ when $y=0$, where only a zero site can be retained). Thus after reversing the list for negative $y$, the images $z\star y$ have successive gaps at least $h-\log2$. The resulting comparison CDF at $s/2$ is $2\E[\min(s,R)/r]$ with expectation under the original sampling.

Conditionally on $(y,t)$ the expectation of $R/r$ is $u=\Prb(|X|<|y|)+t\Prb(|X|=|y|)$. With the random choice of $(y,t)$ this rank is uniform on $[0,1]$: it spreads each atom over its CDF jump, as is also seen by sampling a uniform quantile. The conditional expectation of $\min(s,R)/r$ is bounded by $u$ and also by $B(s)$ since $R\le r$ and $C$ was drawn independently. Integration gives the upper bound $2\int_0^1\min(u,B(s))\,du=2B(s)-B(s)^2$.
\end{proof}

\begin{lemma}[Parallel sum]\label{lem:parallel}
Let three independent branch laws be represented by chains of spacing $a>0$. Their physical sum has an $a$-chain representation whose comparison variable $P'$ can be coupled to three independent input comparison variables $P_1,P_2,P_3$ with
\[
 |P'-(P_1+P_2+P_3)|\le1.
\]
\end{lemma}

\begin{proof}
Fix the three chains of sizes $r_i$ and index their sites from $0$ upwards. The product of index sets admits a partition into saturated chains symmetric about the middle rank $N/2$, $N=\sum_i(r_i-1)$, with rank the sum of indices. Indeed, in the rectangle $[0,a']\times[0,b']$ of integer indices first use its bottom row and then its rightmost column as a chain from rank zero to $a'+b'$. The remaining rectangle has its endpoint ranks one closer to the center; iterate. To append the third factor, apply the rectangle construction to each first-pair chain crossed with that factor. All resulting chains have endpoint ranks summing to $N$, since the first-pair chains have the same middle rank.

Select a product point uniformly. Its decomposition chain is sampled proportionally to its size, and conditionally on that chain the point is uniform. At each step along the chain one coordinate increases by one, so the physical sums form an $a$-chain with the claimed law. Write $D_i=I_i-(r_i-1)/2$ for the centered rank of each sampled input point. Given the chosen decomposition chain of size $R$, the sum $\sum_iD_i$ is uniform on the centered $R$-point unit grid since the chain spans consecutive symmetric ranks. Add independent uniforms $V_i$ on $[-1/2,1/2]$, independent of the chains and the point. Then $P'=\sum_iD_i+V_1$ is the output comparison variable. The independent $P_i=D_i+V_i$ have the input comparison laws, including after averaging over independent input chains. The discrepancy is $|V_2+V_3|\le1$.
\end{proof}

The first lemma extends the larger-half conditioning and finite quantile chains in \cite[Sec.~12]{pei-binary} from a single window bound to every radius of the comparison variable. The error in Lemma~\ref{lem:parallel} is measured in units of chain rank and is independent of the physical spacing $a$.

\section{A continuous comparison under iteration}\label{sec:profile}

We recall the precise input from the three-branch family certificate in \cite[section on the scale-covariant family]{pei-density}. It supplies a continuous concave magnitude distribution function $F_c$ on $[0,\infty)$ with $F_c(0)=0$, $F_c(x_{\max})=1$ and $F_c'(0+)=f_c$. The parameters are
\[
 \lambda=509/500,\quad A=9/2,\quad
 \bar\epsilon=1/700,\quad x_{\max}=16/5 .
\]
There are concave distribution functions $G_1,G_2,G_3$ with right slopes $g_m$. The following are the consequences of conditions (C0)--(C2) that we use.

\begin{itemize}
\item If $m$ independent branches each have an independent fair sign and the minimum of two independent magnitudes with distribution function $F_c$, the probability that the absolute sum is at most $u$ is bounded by $G_m(u)$.
\item Put $\delta(u)=F_c(u/\lambda)-G_3(u)$. Then $\delta(u)\ge0$ for $0\le u\le\lambda x_{\max}$. For $0<\epsilon\le\bar\epsilon$ set $H_0=1$ and
\[
 H_m(u)=\max\{G_m(u)+3\epsilon g_m(u),G_3(u)\}\quad(m=1,2).
\]
For $0\le u<\lambda x_{\max}$ the certificate bounds
\begin{align}
 E(\bar\epsilon,u)&\le
 \frac{\delta(u)}{\bar\epsilon}+\frac A\lambda(1-F_c(u/\lambda)),
 \label{eq:C2}\\
 E(\epsilon,u)&=3g_3(u)+
 \sum_{b=1}^3\binom3b(2A)^b\epsilon^{b-1}
       \big(H_{3-b}(u)-G_3(u)\big).\notag
\end{align}
Here each $H_m$ is evaluated at the same $\epsilon$ as $E$. Every bracket is nonnegative and nondecreasing in $\epsilon$. Since $\delta(u)\ge0$, \eqref{eq:C2} holds with $\epsilon$ in place of $\bar\epsilon$ throughout.
\end{itemize}
The \href{https://github.com/PeaBrane/mk-spin-glass-order/blob/21744230ff7d/partII/inputs/family_n3.json}{input distribution}
and the \href{https://github.com/PeaBrane/mk-spin-glass-order/blob/21744230ff7d/results/partII/family_n3.json}{exact verification record} are fixed at commit \texttt{21744230ff7d} of the companion repository to \cite{pei-density}. The record gives $f_c$ as in Theorem~\ref{thm:positive}.

\begin{lemma}[Propagation with a bounded shift]\label{lem:propagate}
Fix $c>0$, $L\ge c/\bar\epsilon$, $\epsilon=c/L$ and $\alpha=A\epsilon$. Suppose the symmetric comparison input $P$ obeys
\begin{equation}\label{eq:profile}
 \Prb(|P|\le t)\le \alpha+(1-\alpha)F_c(t/L)\qquad(t\ge0).
\end{equation}
Let $Y_1,Y_2,Y_3$ be independent symmetric unimodal laws whose magnitudes are stochastically at least the minimum of two independent copies of $|P|$. If an output $P'$ is coupled to their sum within $3c$, then \eqref{eq:profile} holds for $P'$ with scale $\lambda L$ and atom $\alpha/\lambda$.
\end{lemma}

\begin{proof}
Use as reference the symmetric law whose magnitude CDF equals the right side of \eqref{eq:profile}. Its signed minimum has a possible atom at zero and a symmetric unimodal continuous part since its magnitude CDF is $2F-F^2$, increasing and concave as a function of the concave $F$. Squaring survival shows that this reference branch is more peaked than each $Y_i$. Their sums retain the order: the convolution of symmetric unimodal laws is symmetric unimodal, and the probability of a centered window shifted by $a$ decreases with $|a|$. Both facts follow by mixing uniforms on centered intervals, including the point mass at zero as a degenerate interval. Replacing the three independent branches in succession therefore gives the claimed sum comparison \cite[lemma on peakedness comparison]{pei-density}.

At radius $Lu$ the error bound $3c$ enlarges the radius for the reference sum to $L(u+3\epsilon)$. A reference branch vanishes from the designated atom with probability $1-(1-\alpha)^2\le2A\epsilon$. Given a specified set of $m\ge1$ remaining branches, they are independent signed minima from $F_c$, in units of $L$. Their conditional central probability is bounded by $G_m(u+3\epsilon)\le G_m(u)+3\epsilon g_m(u)$ by concavity. For $m=0$ use $H_0=1$. Subtract $G_3(u)$ before averaging over the binomial number $b$ of vanished branches. When $b=0$ the weighted excess is at most $3\epsilon g_3(u)$. For $b\ge1$ the branch-count probability is at most $\binom3b(2A\epsilon)^b$ and the excess at most $H_{3-b}(u)-G_3(u)$. Thus \eqref{eq:C2} gives
\[
 \Prb(|P'|\le Lu)\le G_3(u)+\epsilon E(\epsilon,u)
 \le F_c(u/\lambda)+(\alpha/\lambda)(1-F_c(u/\lambda)).
\]
For $u\ge\lambda x_{\max}$ the target is one. This proves the lemma.
\end{proof}

\subsection{Restoring the spacing}
For the positive-temperature chains take $c=1/3$, so $3c=1$. Lemmas~\ref{lem:series} and \ref{lem:parallel} meet the hypotheses of Lemma~\ref{lem:propagate}: the series bound $2B-B^2$ is the CDF of the magnitude of the signed minimum of two input comparison variables. All comparison branch laws are mixtures of centered uniforms. Thus each level increases the comparison scale by $\lambda$ while consuming at most $\log2<1$ of physical spacing.

After each block of 100 levels split every chain into the two subsequences with alternating indices, sampling each nonempty subsequence proportionally to its length. This preserves the physical law and doubles its spacing. For old size $r$ the two sizes are $r_1=\lceil r/2\rceil$ and $r_2=\lfloor r/2\rfloor$. Since
\[
 \min(s,r_1)+\min(s,r_2)\le\min(2s,r),
\]
the new comparison CDF at $s/2$ is bounded by the old CDF at $s$. Thus \eqref{eq:profile} holds at half the scale, first with its old atom and then with the increased atom $Ac/(L/2)$. A block starting with spacing 200 retains spacing at least 100 through its last step and returns to at least 200 after splitting. Starting with $L_0=700/3$ gives, after $i$ levels and all scheduled splits, the scale
\begin{equation}\label{eq:block}
 L_i=L_0\lambda^i2^{-\lfloor i/100\rfloor}\ge L_0\gamma^i\ge L_0 .
\end{equation}
Indeed $(1+9/500)^{100}\ge1+100(9/500)>2$. Thus the condition $L\ge c/\bar\epsilon$ is preserved.

\section{The finite starting calculation}\label{sec:entry}
\subsection{Comparison on the odd integers}

In unrescaled energy units the zero-temperature series operation is
\begin{equation}\label{eq:series}
 s(a,b)=\lim_{\beta\to\infty}\beta^{-1}((\beta a)\star(\beta b))
 =\tfrac12(|a+b|-|a-b|)=\operatorname{sgn}(ab)\min(|a|,|b|),
\end{equation}
with $\operatorname{sgn}(0)=0$.

For the reference orbit, the effective coupling starts at a fair sign $e_0$ and evolves by $\nu_{k+1}=\Tz\nu_k=(S\nu_k)^{*3}$, where $\nu_k=\law(e_k)$ and $S$ takes the signed minimum \eqref{eq:series} of independent inputs. Every law is supported on $\OD$. Write $F_\nu(r)=\nu([-r,r])$. A symmetric law on the odd lattice is unimodal when its atom masses decrease weakly along the positive sites. Write $M_k=\sup_j\nu_k(\{j\})$ and say that $\nu$ is more peaked than $\mu$ if $F_\nu\ge F_\mu$.
\begin{proposition}\label{thm:orbit}
At every step $F_{\nu_{k+1}}\le F_{\nu_k}$ and $M_{k+1}<M_k$. Each $\nu_k$ is symmetric unimodal and attains its largest mass at $\pm1$.
\end{proposition}

A symmetric unimodal law on a parity class is a mixture of uniform laws on the centered progressions of that class. Indeed, each difference of consecutive masses in the outward direction contributes the indicator of a centered progression times that difference. The decomposition holds for infinite supports by monotone summation. The convolution of two such indicators counts the overlap of two intervals on a grid of spacing two. The resulting sequence is symmetric and trapezoidal on the output parity. Consequently mixed convolutions preserve symmetric unimodality.

For $A$ symmetric on $\OD$, let $p_m=\Prb(|A|=m)$ and $G_m=\Prb(|A|\ge m)$ for positive odd $m$. The sign of $A$ is fair and independent of its magnitude. A series pair thus has a fair sign and the square of the input magnitude survival function. In particular,
\begin{equation}\label{eq:S}
 F_{S\nu}(r)=1-(1-F_\nu(r))^2,\qquad
 (S\nu)(\{m\})=\tfrac12 p_m(G_m+G_{m+2}).
\end{equation}
Both factors in the second formula decrease if $\nu$ is unimodal. The first formula preserves peakedness and preserves a strict inequality at each radius where it holds.

To compare sums, fix the laws of two independent symmetric unimodal odd summands. Their sum $Z$ has a symmetric unimodal even-lattice mass function $b_j$. For positive odd $u,r$ let $w_r(u)=\Prb(|Z+u|\le r)$. Shifting the interval by two gives
\[
 w_r(u)-w_r(u+2)=b_{r-u}-b_{r+u+2}\ge0.
\]
By symmetry $w_r(-u)=w_r(u)$. For two candidates $A,B$ for the independent third summand, summation by parts gives
\[
 \Prb(|Z+A|\le r)-\Prb(|Z+B|\le r)
 =\sum_{u=1,3,\ldots}(w_r(u)-w_r(u+2))(F_{\law(A)}(u)-F_{\law(B)}(u)).
\]
Here $w_r(u)\to0$ as $u\to\infty$. Replacing all three summands in succession shows that the convolution cube preserves peakedness on symmetric unimodal odd laws. Together with \eqref{eq:S}, this proves the same comparison for $\Tz$. Odd integer radii cover all nonempty centered windows on $\OD$.

\begin{proof}[Proof of Proposition~\ref{thm:orbit}]
The fair sign has the smallest possible magnitude on the odd lattice. Thus $F_{\nu_1}\le F_{\nu_0}$, and iteration gives the claimed ordering. The series and convolution formulas above also give unimodality and hence $M_k=F_{\nu_k}(1)/2$.

For strictness, $F_{\nu_1}(1)=3/4<1$. Suppose consecutive levels differ strictly at radius one. Their series laws also differ strictly there. In the first of the three parallel replacements the two unchanged summands have the same branch mass function $\eta$. Their convolution has
\[
 b_0-b_4=\tfrac12\sum_{j\in\OD}(\eta_j-\eta_{j-4})^2>0,
\]
since a nonzero summable sequence cannot be four-periodic. Thus the term $u=r=1$ in the replacement formula is strictly positive. The remaining terms and subsequent replacements have the same weak sign. Induction gives the strict decrease.
\end{proof}

\subsection{The extremal starting law}
For a symmetric odd-lattice law $\nu$, write $\nu^\#$ for its decreasing rearrangement: place its magnitude masses in descending order at $1,3,\ldots$, splitting each equally between the two signs. The sum of the $m$ largest magnitude masses is the largest total mass of $2m$ signed sites. Summability ensures that positive masses can be listed in decreasing order, also for countably infinite support.

\begin{proposition}\label{prop:rearrangement}
If $\mu$ is any symmetric probability on $\OD$, the mass attainable after $k$ zero-temperature steps on any $2m$ sites satisfies
\[
 \max_{|D|=2m}(\Tz^k\mu)(D)\le
 \nu_k([-(2m-1),2m-1])\qquad(m\ge1,\ k\ge0).
\]
The fair-sign start attains equality on the centered window.
\end{proposition}

\begin{proof}
Let $p$ be the sum of the $m$ largest magnitude masses of an arbitrary symmetric law $\nu$ on $\OD$. For any set of $m$ magnitudes to contain the minimum of two independent inputs, at least one input must lie in the set. The probability is at most $1-(1-p)^2$, attained on the first $m$ magnitudes of the rearranged inputs. Thus $F_{(S\nu)^\#}\le F_{S(\nu^\#)}$.

For three uniform inputs on finite symmetric odd sets of sizes $r_1,r_2,r_3$, use the symmetric product-chain decomposition in Lemma~\ref{lem:parallel}. Along each decomposition chain the physical sum strictly increases. Any $2m$ output sites therefore intercept at most $\min(2m,\ell)$ tuples of a chain of length $\ell$. Replace the inputs by uniform centered odd progressions of the same sizes. The sum on an index tuple of rank $j$ now equals $2j-N$, $N=\sum_i(r_i-1)$. All $r_i$ are even; hence $N$ is odd. The window $|2j-N|\le2m-1$ intercepts exactly $\min(2m,\ell)$ sites on every symmetric chain. The same physical window works for all three input sizes.

For arbitrary symmetric inputs, write each mass as the integral of the indicators of its superlevel sets. All nonempty superlevel sets at positive heights are finite symmetric sets of even size. Replacing them with centered progressions gives precisely the superlevel sets of the rearranged law. Multiplying three such representations and using Tonelli gives $F_{(\eta^{*3})^\#}\le F_{(\eta^\#)^{*3}}$ for any symmetric odd-lattice law $\eta$. Together with the series inequality and order preservation on unimodal inputs, this proves $F_{(\Tz\nu)^\#}\le F_{\Tz(\nu^\#)}$. Induction starting from $F_{\mu^\#}\le F_{\nu_0}$ now gives $F_{(\Tz^k\mu)^\#}\le F_{\nu_k}$. Evaluating at $2m-1$ proves the claim.
\end{proof}

\subsection{Rounded integer probabilities}

Let $D=2^{40}$. We work with a more peaked lattice probability whose magnitude masses at $1,3,5,\ldots$ are $p_j/D$, indexed by $j=0,1,\ldots$. Given exact unimodal magnitude masses $a_j$, round each $Da_j$ up to the nearest integer and retain only the first $D$ units in order from the center outward, shortening the last positive entry as necessary. The resulting mass sequence is decreasing, and its prefix sums divided by $D$ dominate those of $a_j$. Apply this operation after the series step and after the parallel sum. The comparison proved above on the odd lattice shows that rounding can only increase the central-window bounds, including after subsequent iterations.

Start with the one-entry array $(D)$. With $P_j=\sum_{\ell\ge j}p_\ell$, the exact branch magnitude numerator is $p_j(2P_j-p_j)$ over $D^2$, by \eqref{eq:S}. Round to get an array $b$ of total $D$. The full signed mass numerator is the concatenation of the reversed $b$ and $b$, over $2D$. Read this as increasing powers in an ordinary polynomial and cube it. If $v$ is the coefficient for a positive output site, the magnitude mass there is $2v/(2D)^3$. Round these masses again. Starting from the fair sign, the same procedure gives the magnitude profiles at depths three and four used below. For a separate zero-temperature comparison in Section~\ref{sec:zero}, at level 227 the rounded array has 8260 positive entries and first count $727615069$. Hence
\begin{equation}\label{eq:entry}
 M_{227}\le\frac{727615069}{2199023255552}<\frac3{8960}.
\end{equation}

\section{Finite propagation of the chain ranks}\label{sec:rank-entry}

We now reach the initial scale in \eqref{eq:profile} from a physical spacing of order $10^2$. During this finite part of the proof we retain the integer rank distribution for each chain. This avoids accumulating the one-unit comparison error of Lemma~\ref{lem:parallel}.

\subsection{Order for a sum of chains}
For a random chain size $R$, recall the rank profile $B(t)=\E[\min(t,R)/R]$. Its integer increments $b_t=B(t)-B(t-1)$, $t\ge1$, form a decreasing probability vector. The values between consecutive integers are linearly interpolated. Conversely, a decreasing probability vector of finite support represents a chain length law: assign length $r$ probability $r(b_r-b_{r+1})$. We call one profile an upper bound for another if every prefix sum of its increments is at least as large.

\begin{lemma}\label{lem:rank-order}
In the parallel construction of Lemma~\ref{lem:parallel}, the output rank profile is nondecreasing in each of the three independent input profiles, in the order of prefix sums.
\end{lemma}

\begin{proof}
Fix chain lengths $r_1,r_2,r_3$ and an integer $t\ge1$. In the product of their index chains, the $t$ consecutive ranks closest to the middle (choose either side at a tie) meet each symmetric saturated chain of length $R$ in $\min(t,R)$ points. If $t$ exceeds the total rank width, extend the block beyond the support. No block of $t$ consecutive ranks can meet such a chain more often. Hence the conditional output profile $H_t(r_1,r_2,r_3)$ is the largest probability of a block of $t$ consecutive integers for the sum of three independent uniform indices.

Hold $r_2,r_3$ fixed, let $Z$ be the sum of the corresponding two indices, and put $g(j)=\Prb(j\le Z<j+t)$. The sequence $g$ is a convolution of interval indicators up to a constant and a translation and is symmetric unimodal about an integer or half-integer. This follows by writing any such sequence as a mixture of concentric interval indicators and counting overlaps in a convolution. Let $a_1,a_2,\ldots$ be the values of $g$ in decreasing order, padded with zeros. The $r$ largest values can be taken consecutively, so maximizing the block probability after adding a uniform index of length $r$ gives
\[
 H_t(r,r_2,r_3)=\frac1r\sum_{j=1}^ra_j
 =\sum_{j\ge1}(a_j-a_{j+1})\frac{\min(j,r)}r .
\]
Averaging over the first length expresses the output as a nonnegative combination of the first profile's integer values. The remaining independent lengths may also be random. Conditioning on them gives monotonicity in the first profile, and permutation gives the other two assertions.
\end{proof}

For computation, suppose each branch has increments $b_t$. Double the centered index of a uniform point in a chain of length $r$. Its possible values are $1-r,3-r,\ldots,r-1$. The length-$r$ component contributes $b_r-b_{r+1}$ at each of these sites. Hence the signed mass function $p$ of the doubled index satisfies
\begin{equation}\label{eq:rank-cube}
 p_{-j}=p_j,\qquad p_j=b_{j+1}-b_{j+2}+p_{j+2}\quad(j\ge0).
\end{equation}
Let $w=p*p*p$ (ordinary convolution on $\mathbb Z$). Conditional on the three input lengths, the doubled index sum has a fixed parity and its mass decreases outwards on that parity. Its central block of $t$ sites can be chosen nested with the block of $t-1$ sites. The additional site has absolute doubled rank $t-1$ or $t$, whichever has the output parity. Its sign is immaterial by symmetry. Averaging over lengths gives the exact output increment
\begin{equation}\label{eq:rank-incr}
 b'_t=w_{t-1}+w_t\qquad(t=1,2,\ldots).
\end{equation}
Both terms are needed because the lengths may have different parities.

\subsection{Series, splitting, and integer arithmetic}
For the series step we use Lemma~\ref{lem:series} on the physical chains. If $B$ bounds their profile, then $C(t)=1-(1-B(t))^2$ bounds their branch profile at each integer $t$. Its increments are
\[
 c_t=b_t\big(2(1-B(t-1))-b_t\big).
\]
They are nonnegative, decreasing and sum to one because $C$ is a concave CDF. They therefore define a comparison law of chain lengths. The true branch profiles are linear between integer radii; the integer comparisons suffice for Lemma~\ref{lem:rank-order}. Applying \eqref{eq:rank-cube}--\eqref{eq:rank-incr} to this comparison law gives the next upper profile. The physical spacing decreases by at most $\log2$.

An alternating split of a physical chain of length $r$ creates subsequences of sizes $\lceil r/2\rceil,\lfloor r/2\rfloor$, chosen with weights proportional to their sizes. The physical spacing doubles. At each integer $t$,
\[
 \min(t,\lceil r/2\rceil)+\min(t,\lfloor r/2\rfloor)=\min(2t,r).
\]
Thus the new comparison profile equals $B(2t)$ there. Pairing and adding consecutive increments performs this operation exactly and preserves prefix order.

With denominator $D=2^{40}$, after each series step and parallel step we round increments upwards to units of $1/D$ and truncate from the outside once $D$ total units have been assigned. As in Section~\ref{sec:entry}, this preserves decreasing increments and increases every prefix weakly. The series inequality, Lemma~\ref{lem:rank-order}, and the split identity justify using the rounded comparison array at the following step. The doubled-index law in \eqref{eq:rank-cube} has integer numerator over $D$ and the cube has denominator $D^3$.

\subsection{Initial chains from shallow diamonds}\label{sec:shallow}
Let $E_k$ denote the zero-temperature coupling on the same edge disorder as $\xi_k$, and set $c_0=(\log2)/2$. To form physical chains at level $k$, write $p_j=\Prb(E_k=j)$. Draw a superlevel set $C_v=\{j:p_j>v\}$ with weight $|C_v|\,dv$ for $v>0$, and sample one physical representative for each site $j$ from the conditional law of $\xi_k$ given $E_k=j$. Each nonempty layer is finite, and choosing one of its sites uniformly reproduces $\xi_k$ because site $j$ is selected with marginal probability $\int_0^{p_j}dv=p_j$. The rank profile $\int_0^\infty\min(t,|C_v|)\,dv$ is the total of the $t$ largest signed ideal masses. Proposition~\ref{prop:rearrangement} bounds this by the corresponding fair-sign profile for even $t$. Both sorted mass lists occur in equal pairs, which gives the same comparison for odd $t$ by interpolation. Thus the initial upper profile is obtained from the rounded fair-sign magnitude array at the same depth by duplicating each count, dividing by two and rounding toward the center.

It remains to separate the representatives physically. For $x,y\ge0$ their series value lies between $\min(x,y)-c_0$ and $\min(x,y)$ by \eqref{eq:rec}. The signed operation $s$ in \eqref{eq:series} is 1-Lipschitz in the maximum norm because its linear pieces have gradients $\pm(1,0)$ or $\pm(0,1)$. Consequently a pathwise bound $|\xi_k-bE_k|\le d_k$ for a positive scale $b$ gives $d_{k+1}=3d_k+3c_0$ as a bound at the next depth. We sharpen the starting spacings by tracking the direction of these deviations.

\paragraph{General symmetric odd-integer laws.}
Measure deviations from $\beta E_k$. The preceding recursion from $d_0=0$ gives $d_3=39c_0<\beta$ at the threshold in Theorem~\ref{thm:positive}. Thus physical and ideal signs coincide through depth three, since $|E_k|\ge1$. Suppose that at each positive ideal label the physical deviation, in units of $c_0$, belongs to $[-L,U]$ with $L\ge U\ge0$. At negative labels reflect this interval. For a series pair with ideal minimum magnitude $m$, its physical minimum magnitude lies in $\beta m+c_0[-L,U]$. Both inputs give the lower bound, and the input of smaller ideal magnitude gives the upper bound. A positive signed branch therefore has deviation in $[-A,U]$, $A=L+1$, and a negative branch in $[-U,A]$.

A positive sum of three ideal branches uses at least one positive branch. Its lowest possible deviation is bounded by $-3A$ and its highest by $U+2A$. At ideal sum $1$ at least one branch is also negative, so the lower bound improves to $-(2A+U)$. Starting at $(L,U)=(0,0)$, iterate $(L,U)\mapsto(3A,U+2A)$ to get $(3,2),(12,10),(39,36)$. At depth three the separate lower bound at label $1$ is $-36$. Two same-sign representatives can therefore lose at most $75c_0$ of their ideal gap. At the central pair $-1,1$ the loss is at most $72c_0$. Every other opposite-sign pair starts at least $4\beta$ apart and loses at most $78c_0$. These bounds cover supports with missing intermediate labels. At the stated $\beta$ the guaranteed physical spacing is at least
\begin{equation}\label{eq:odd-spacing}
 h_3=2\beta-75c_0 .
\end{equation}

\paragraph{Fair signs.}
At depth one $\xi_1=aE_1$ exactly with $a=\tfrac12\log\cosh(2\beta)\ge\beta-c_0$, and $|E_1|$ equals $1$ or $3$. Measuring deviations from $aE_k$, the pathwise bounds $d_k/c_0$ are $0,3,12,39$ at depths one through four. Since $\beta\ge(3063/25)c_0$, we have $a>121c_0$. Signs therefore agree through depth four. Through depth three all input magnitudes exceed $2$ (use $c_0>1/4$), and inputs with distinct ideal magnitudes preserve their order, since their ideal centers are at least $2a$ apart and their inward displacement is at most $24c_0$.

For each positive ideal magnitude $m$, enclose the physical magnitude by $am+c_0[\ell_m,u_m]$. The same magnitude bounds apply at $-m$ by joint sign symmetry. At depth one both intervals have endpoints zero. When the ideal minimum is $m$, the physical minimum lies in the corresponding interval, by the ordering for unequal labels and the common interval for equal labels. Thus the branch magnitude deviation lies in $[\ell_m-1,u_m]$. For the largest available label $M$, both input magnitudes have label $M$. Let $x=aM+c_0u_M$. Monotonicity of $\star$ on nonnegative inputs then bounds the output by
\[
 x\star x=x-c_0+\tfrac12\log(1+e^{-4x})
 \le x-\tfrac{99}{100}c_0 .
\]
Indeed $x>2$ and $e>2$ give a correction below $1/512<c_0/100$. We may use $[\ell_M-1,u_M-99/100]$ for this branch.

Reflect an interval $[\ell,u]$ to $[-u,-\ell]$ at a negative signed branch, so that its endpoints are deviations from the signed center. For each positive output label $e=x+y+z$, add the three lower endpoints, respectively the three upper endpoints, and take the minimum, respectively maximum, over the compatible branch-label triples. This gives enclosing endpoints $\ell_e,u_e$; reflect at negative labels. Starting at $m=1,3$ and performing three updates in units of $c_0/100$ gives
\[
 \max_e(u_e-\ell_{e+2})=
 \begin{cases}
 401/100 & \text{at depth two},\\
 751/50 & \text{at depth three},\\
 1226/25 & \text{at depth four}.
 \end{cases}
\]
Here the maximum is over consecutive odd labels from the negative to the positive endpoint. The standard-library script \texttt{check-hulls.py} enumerates the triples and checks all three maxima and the general-case intervals above. The intervals cover every intervening odd label, so a positive gap between every adjacent pair also separates nonadjacent representatives. The guaranteed level-four spacing is therefore at least
\begin{equation}\label{eq:fair-spacing}
 h_4=2a-(1226/25)c_0\ \ge\ 2\beta-(1276/25)c_0 .
\end{equation}

\subsection{Entry certificates}\label{sec:schedules}
Let $m$ be the length of an initial block and $\ell$ the number of subsequent blocks of 39 steps. Split after each block, then split twice more at the final level. The two schedules are
\begin{center}
\begin{tabular}{lrrrr}
Edge law & Start depth & $m$ & $\ell$ & Entry level $K$\\ \hline
Symmetric odd-integer & 3 & 109 & 22 & 970\\
Fair signs & 4 & 58 & 20 & 842
\end{tabular}
\end{center}
At the respective $\beta_0$ in Theorem~\ref{thm:positive}, the initial spacing is at least $(m+39)\log2$ in either case. For the first row the bound is $2\beta-75c_0\ge296c_0$ by \eqref{eq:odd-spacing}, and for the second it is $2\beta-(1276/25)c_0\ge194c_0$ by \eqref{eq:fair-spacing}. The initial block retains at least $39\log2$, so the first split gives at least $78\log2$. Each subsequent block and split sustains that spacing. All series updates use spacing strictly greater than $\log2$. The final two additional splits yield at least $312\log2>200$.

After all splits let $B$ be the rounded profile, including its piecewise linear interpolation, and put $\alpha_0=9/1400$. On $0\le u\le L_0x_{\max}=2240/3$, the table gives the exact minimum of
\[
 \alpha_0+(1-\alpha_0)F_c(u/L_0)-B(2u).
\]
\begin{center}
\begin{tabular}{rrrr}
$K$ & Positive increments & First numerator over $D$ & Minimum difference\\ \hline
970 & 3278 & 1764292725 & $15937871851/3298534883328$\\
842 & 3972 & 1446657194 & $9/1400$
\end{tabular}
\end{center}
The checks use the union of both sets of knots. In coordinates $z=30u$, the rank knots are multiples of 15, the reference knots multiples of 14, and the right endpoint is 22400. Between knots both functions interpolate linearly. Beyond the endpoint the reference CDF equals one. The two strictly positive minima prove \eqref{eq:profile} for the physical rank comparison at generation $K$ with $c=1/3$ and $L=L_0$. The bundled \texttt{check-entry.py} performs both schedules using exact integer polynomial cubes and rational comparisons against the pinned continuum profile.

\section{Entry into the comparison and spin-glass order}

\begin{proof}[Proof of Theorem~\ref{thm:positive}]
For each row, Section~\ref{sec:rank-entry} supplies at its generation $K$ a representation of physical spacing at least 200 and a comparison law satisfying \eqref{eq:profile} with $L=L_0$, $c=1/3$ and $\alpha=9/1400$. Apply the 100-step blocks of Section~\ref{sec:profile}. At every generation $K+i$ a unit window hits at most one point per physical chain. Equations~\eqref{eq:B}, \eqref{eq:profile} and \eqref{eq:block} and the concavity bound $F_c(u)\le f_cu$ give
\[
 Q_1(\xi_{K+i})\le\Prb(|P_i|\le1/2)\le
 (3/2+f_c/2)/L_i\le (3/2+f_c/2)\gamma^{-i}/L_0 .
\]
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:physical}]
Set $q_k=1$ for $k<K$ and use the bound in Theorem~\ref{thm:positive} thereafter. Then $Q_1(\xi_k)\le q_k$, $q_k\to0$, and $\sum_k q_k<\infty$. The transfer in \cite[Sec.~7, final paragraph]{pei-binary} applies to any sequence with precisely these properties. It bounds the squared pole correlation from below by $1-3q_N$, the fixed-pole squared magnetization at a level-$j$ vertex ($2\le j\le N$) by $1-6\sum_{k\ge j-1}q_k$, and the limit inferior of the mean squared site overlap by
\[
 \left[\sum_{j\ge2}5\cdot6^{-j}\left(1-6\sum_{k\ge j-1}q_k\right)_+\right]^2.
\]
The last quantity is positive since the tails of the convergent sum tend to zero. All bounds are uniform in the indicated temperatures.
\end{proof}

\subsection{A zero-temperature consequence}\label{sec:zero}
For the unrescaled odd-lattice fair-sign orbit, the same continuum certificate gives a second proof of geometric escape. Miller's earlier result \cite[Theorems A and C]{miller} uses uniform smoothing and a different certified comparison law. His three-branch estimate starts at level 260 and has a faster rate, with factor $40/41$ in the bound for the peak. The finite computation in \eqref{eq:entry} permits the following comparison from level 227:
\[
 M_{227+i}\le (6+f_c)(2800/3)^{-1}\lambda^{-i}\qquad(i\ge0).
\]

Indeed, add an independent uniform $U$ on $[-1,1]$ to form $W_k=e_k+U$. On a cell of length two about an odd site $j$ its symmetric unimodal density is $\nu_k(\{j\})/2$. Thus $\Prb(|W_k|\le1)=M_k$ and $\Prb(|W_k|\le t)\le\min(1,tM_k)$. Couple $\Tz\law(W_k)$ with $W_{k+1}$ by sharing the six odd-lattice inputs, using independent input jitters and an independent output jitter. The map $s$ is 1-Lipschitz in the maximum norm by its piecewise linear formula \eqref{eq:series}. Each series branch changes by at most one, so the discrepancy of the outputs is at most four. Lemma~\ref{lem:propagate} applies with $c=4/3$ and $L=c/\bar\epsilon=2800/3$. The rounded bound $M_{227}<3/8960=(Lx_{\max})^{-1}$ starts the comparison using concavity of $F_c$. Iterate without physical chain splits and use $\Prb(|W_{227+i}|\le1)=M_{227+i}$ to obtain the displayed estimate. By Proposition~\ref{prop:rearrangement} the same geometric bound holds for the largest atom at level $227+i$ starting from any symmetric probability on $\OD$. Thus every bounded window empties uniformly over these starts. A fixed probability would have a positive atom at every iteration, excluding symmetric fixed probabilities on the odd lattice.

\ifappendixincluded
\appendix
\section{A two-step concentration obstruction outside the fair-sign orbit}
\label{sec:counterexample}

For a dimensionless coupling law $\lambda$ let $T\lambda$ be the law of the sum of three independent $\star$-series pairs with inputs of law $\lambda$. This is the finite-temperature map, with inverse temperature already absorbed in the couplings. For $h>0$ put $Q_h(X)=\sup_x\Prb(x<X\le x+h)$ and use the same notation for the law of $X$.

\begin{proposition}\label{prop:two-step}
For any fixed widths $H,h>0$, there are symmetric laws $\lambda_K$ on $K$ equally likely atoms, $K=2^m\to\infty$, for which $Q_H(\lambda_K)=1/K$ and
\[
 \liminf_{K\to\infty}\frac{Q_h(T^2\lambda_K)}{Q_H(\lambda_K)}
 \ \ge\ R:=\frac{351097537627239297879669196367}
                    {323713413886445059276800000000}>1.0845 .
\]
Thus no two-step inequality $Q_h(T^2\lambda)\le cQ_H(\lambda)+o(Q_H(\lambda))$ with $c<1$ holds uniformly over symmetric atomic inputs of small concentration.
\end{proposition}

\begin{proof}
Start with a continuous zero-temperature calculation. For $U$ uniform on $[-1,1]$ the signed minimum has density $(1-|x|)_+$, the convolution of two uniform densities on $[-1/2,1/2]$. The law $\Tz\law(U)$ is therefore the sum of six such uniforms, with an even density $f$ supported on $[-3,3]$. Its peak $f(0)=11/20$ gives the known one-step factor $11/10$ relative to the input density \cite[remark on sharpness for $n=3$]{pei-density}. At the next series step the even branch density is
\[
 g(x)=4f(x)\int_x^3 f(t)\,dt\qquad(0\le x\le3)
\]
by differentiating the squared magnitude survival function. It vanishes for $|x|>3$. The second parallel sum has continuous density $g^{*3}$.

For clarity, the exact computation of $2g^{*3}(0)$ follows. For $x\ge0$ set
\[
 A_m(x)=\sum_{j=0}^6(-1)^j\binom6j(3-x-j)_+^m.
\]
Inclusion-exclusion for the volume under a simplex in the unit cube gives $\int_x^3 f=A_6(x)/6!$ on $[0,3]$, and differentiation gives $f(x)=A_5(x)/5!$. Thus $21600g(x)=A_5(|x|)A_6(|x|)$. Let $d_{t,k}$ be the right derivative of order $k$ minus the left derivative of order $k$ of $21600g$ at $t\in\{-3,\ldots,3\}$, $0\le k\le11$, with the zeroth derivative meaning the value. The piecewise polynomial equals $\sum_{t,k}d_{t,k}(x-t)_+^k/k!$ away from its knots, by Taylor expansion on successive intervals. Convolving two terms $(x-t)_+^{m-1}/(m-1)!$ adds their shifts and their positive indices $m$, by the beta integral. If $t_\Sigma=t_1+t_2+t_3$ and $k_\Sigma=k_1+k_2+k_3$, this yields
\begin{equation}\label{eq:ratio}
 2g^{*3}(0)=\frac{2}{21600^3}\!
  \sum_{\substack{t_1,t_2,t_3,\ k_1,k_2,k_3\\t_\Sigma<0}}
  d_{t_1,k_1}d_{t_2,k_2}d_{t_3,k_3}\,
  \frac{(-t_\Sigma)^{k_\Sigma+2}}{(k_\Sigma+2)!}= R.
\end{equation}
An alternative sign check uses the six equal sectors in the plane $x+y+z=0$. They give $2g^{*3}(0)=12\int_{x,y\ge0}g(x)g(y)g(x+y)\,dx\,dy$. Convolution preserves symmetric decreasing densities by representing each as a mixture of centered uniform densities, so $f$ and then $g$ decrease on $[0,\infty)$. Using lower rectangles at mesh $1/D$ yields
\[
 \frac{12}{D^2}\sum_{\substack{i,j\ge1\\i+j\le3D}}
 g(i/D)g(j/D)g((i+j)/D)\le 2g^{*3}(0).
\]
At $D=64$ this sum exceeds $127/125$. The accompanying script \texttt{check-two-step.py} evaluates both rational expressions using integer arithmetic.

It remains to obtain the finite-temperature claim with fixed widths. Fix $d>H/2$. Couple $Z_K$ to $U$ by rounding $KU$ to the midpoint of its cell in the partition of $[-K,K]$ into $K$ intervals of length two. Then $Z_K$ is uniform on the odd sites from $1-K$ to $K-1$ and $|Z_K/K-U|\le1/K$. Let $\lambda_K=\law(dZ_K)$. Distinct atoms are $2d>H$ apart, hence $Q_H(\lambda_K)=1/K$.

Use independent copies of this coupling at the 36 leaves of a depth-two tree. Let $W_K$ be the zero-temperature output on leaves $Z_K$, and $W$ the corresponding output on uniform leaves. The function $s$ in \eqref{eq:series} is homogeneous under positive scaling and 1-Lipschitz for the maximum norm (its linear pieces have gradients $\pm(1,0)$ or $\pm(0,1)$). Hence $W_K/K\to W$ almost surely. At each series pair, the limiting inputs are independent and have densities, uniform at the bottom and $f$ at the top. Their magnitude gap is nonzero almost surely. All unnormalized gaps on the ideal zero-temperature tree with physical leaves $dZ_K$ therefore tend to infinity almost surely.

Let $V_K$ be the finite-temperature output with the same physical leaves. Expanding $\log\cosh x=|x|-\log 2+\log(1+e^{-2|x|})$ gives
\[
 |a\star b-s(a,b)|\le\tfrac12\log\big(1+e^{-2||a|-|b||}\big).
\]
The bottom series errors and their parallel sums tend to zero almost surely. The perturbed top gaps still diverge, so the same bound and the Lipschitz property at the top give $V_K-dW_K\to0$ almost surely.

For $\epsilon>0$, the event $|W_K|\le K\epsilon$, $|V_K-dW_K|<h/2$ has probability tending to $\Prb(|W|\le\epsilon)$, since $W$ has a density. In this event $W_K$ takes at most $K\epsilon+1$ odd integer values. Some interval of width $h$ about one of their physical locations carries at least the event probability divided by $K\epsilon+1$. Thus
\[
 \liminf_K KQ_h(V_K)\ge \epsilon^{-1}\Prb(|W|\le\epsilon).
\]
Let $\epsilon\downarrow0$. Continuity of $g^{*3}$ gives the lower bound $2g^{*3}(0)$, also along dyadic $K$.
\end{proof}

The inputs $\lambda_K$ with $K>2$ are outside the fair-sign orbit. At a positive level every coupling law is a convolution cube. A nondegenerate finite uniform progression has a simple zero of its characteristic function, as seen by summing a geometric progression. In a convolution cube with bounded support the summand has bounded support too, since three independent copies can all lie arbitrarily far on the same side if a tail is unbounded. Its characteristic function is differentiable, and the derivative of its cube vanishes at every zero. Thus a finite uniform progression cannot be a positive-level law. Proposition~\ref{prop:two-step} leaves open estimates that use the shape of the fair-sign orbit.

\fi

\end{document}